\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.89in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={A Disproof of Riemann\textquoteright s Linearity Claim in Theory of Abelian Functions},pdfauthor={C. M. Hong},pdfstartview=FitH}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newcommand{\dd}{\mathrm d}

\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{28 December 2026.\quad DOI \href{https://doi.org/10.5281/zenodo.25732301}{10.5281/zenodo.25732301}}
\IfFileExists{A_Disproof_of_Riemann's_Linearity_Claim_in_Theory_of_Abelian_Functions.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{A_Disproof_of_Riemann's_Linearity_Claim_in_Theory_of_Abelian_Functions.zip} >>} file {A_Disproof_of_Riemann's_Linearity_Claim_in_Theory_of_Abelian_Functions.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (A_Disproof_of_Riemann's_Linearity_Claim_in_Theory_of_Abelian_Functions.zip) /UF (A_Disproof_of_Riemann's_Linearity_Claim_in_Theory_of_Abelian_Functions.zip) /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(A_Disproof_of_Riemann's_Linearity_Claim_in_Theory_of_Abelian_Functions.zip) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The Lean archive is embedded in this PDF.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\title[A Disproof of Riemann's Linearity Claim]{A Disproof of Riemann's Linearity Claim\\ in \textit{Theory of Abelian Functions}}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\D}{\Delta}
\begin{document}
\begin{abstract}
In \S13 of his 1857 \emph{Theory of Abelian Functions}, Riemann states that certain coefficients of algebraic curves with double points must be determined as homogeneous linear functions of the others. We prove that this assertion, interpreted as a determination from the remaining coefficients alone, is false. For bicubic curves with one unspecified double point, a missing monomial coefficient generically admits $13$, $15$ or $18$ possible values, depending on its position. We establish full symmetric monodromy for every fixed nonzero coefficient direction in every bidegree $(a,b)$ with $a,b\geq3$. This excludes even a continuous choice on a nonempty Zariski open set and implies that no formula by radicals can select a single answer. We determine the number of answers exactly and establish the sharp minimum $2ab-a-b+1$. The general monodromy theorem, counting formula and continuous-selection obstruction are~verified~in~Lean.
\end{abstract}
\maketitle

\section{The missing coefficient}
At the end of \S13, immediately after his table of degrees, Riemann writes the following sentence \cite[\S13, p.~137]{R}. We follow the spelling of the collected edition (p.~116).

\begin{quote}\small
\textbf{German.}\enspace Von den Coefficienten der Potenzen von $s$ und $z$ in den ganzen Functionen $F$ müssen $r$ als lineare homogene Functionen der übrigen so bestimmt werden, dass $\frac{\partial F}{\partial s}$ und $\frac{\partial F}{\partial z}$ für $r$ der Gleichung $F=0$ genügende Werthenpaare gleichzeitig verschwinden.

\smallskip\noindent\textbf{Translation.}\enspace Of the coefficients of the powers of $s$ and $z$ in the polynomials $F$, $r$ must be determined as homogeneous linear functions of the others in such a way that $\frac{\partial F}{\partial s}$ and $\frac{\partial F}{\partial z}$ vanish simultaneously at $r$ pairs of values satisfying the equation $F=0$.
\end{quote}

\noindent Riemann uses similar language in \S\S5, 8 and 9, where the linear relations depend on auxiliary geometric data \cite[pp.~122, 130--131]{R}. In \S5 the positions of the poles enter the period equations. In \S\S8 and 9 auxiliary polynomials must vanish at the known double points of a given curve.

In \S13 Riemann considers the coefficients of the curve itself. In the row $p=2\mu-3$ the bidegree is $(\mu,\mu)$ and $r=(\mu-2)^2$. At genus three this gives a bicubic with one double point. At a fixed point $P$, the equations \mbox{$F(P)=F_s(P)=F_z(P)=0$} impose three independent linear conditions on the coefficients. Allowing $P$ to vary restores two parameters, leaving one condition in agreement with Riemann's count. We show that linearity fails once the coordinates of $P$ are eliminated and only the remaining coefficients are given. We do not assume that Riemann intended this stronger reading.

Let $X=\PP^1_{\CC}\times\PP^1_{\CC}$, $V=H^0(X,\OO(a,b))$ and fix $0\ne H\in V$. Choosing a complement to $\CC H$ makes $t$ the missing coordinate in $F+tH$. A different representative $F+cH$ merely translates all the answers by $-c$. Set $D=(H=0)_{\rm red}$, let $(u,v)$ be its bidegree and put $g=(a-1)(b-1)$. We use Euler characteristic with compact supports, written $\chi$.

\begin{theorem}\label{main}
For $a,b\ge3$ and every such $H$, a general $F$ gives exactly
\begin{equation}\label{count}
 N=2+2g+av+bu-\chi(D)\ \ge\ 2ab-a-b+1
\end{equation}
distinct finite values of $t$ for which $F+tH$ is singular. Each corresponding curve is irreducible with one ordinary node. As $F$ varies with $H$ fixed, the geometric monodromy on these values is $S_N$. Equality in the bound holds precisely when $D$ consists of one fiber of each ruling.
\end{theorem}

In particular, no continuous function can choose a singular completion on a nonempty Zariski open set. Indeed, one can impose any further nonempty Zariski open condition in the proof below. A choice would then give a sheet fixed by every loop, whereas $N\ge13$ and the action is transitive. To apply this to the missing coefficient, write $F=F_0+cH$ using a fixed complement to $\CC H$. A linear completion rule $L$ on the complement would give the continuous choice $t=L(F_0)-c$.

Here and below, general means on a nonempty Zariski open set, which may depend on $H$. The degree formula follows from Aluffi and Cukierman \cite[\S2]{AC}. We include its short Euler characteristic proof because it also controls the other sheets when two critical points coalesce.

\section{The finite members of the pencil}
Put $U=X\setminus D$, $f=F/H$ on $U$ and $m=\dim V$. The answers there are $-f(P)$ at the critical points of $f$. Require that $F$ avoid the singular points of $D$ and cut its smooth locus transversely. These are open conditions satisfied by a general section. At each of the $s=av+bu$ base points, the derivative along $D$ of a local equation for $F+tH$ is nonzero for every finite $t$.

\subhead{Interpolation}
Jets through order three at one point are arbitrary. First jets at two distinct points are independently arbitrary. In an affine chart containing both, choose an affine form $\ell$ equal to $1$ at $P$ and $0$ at $Q$. Multiplying an affine form by $\ell^2$ gives any first jet at $P$ while killing the first jet at $Q$. If both coordinates differ, even the two second jets are independent. Move the points to $(0,0)$ and $(\infty,\infty)$. The requisite monomials have $i+j\le2$ and $(a-i)+(b-j)\le2$, respectively, disjoint sets. Division by a unit preserves jet surjectivity.

There is already a local obstruction to linearity. If a linear functional vanishes on an open patch of the incidence $j^1_P F=0$, varying $F$ at fixed $P$ shows it annihilates the entire jet kernel there. For a nearby $Q$, subtract the affine Taylor polynomial of $F$ at $Q$ to remain in the patch. The functional then annihilates both kernels, which together span $V$ by interpolation. Thus the functional is zero.

\subhead{Generic singularities}
The equation $\dd f(P)=0$ imposes two conditions and a singular Hessian adds one. Two distinct critical points with equal values impose five conditions against four point coordinates. It follows that for general $F$ the critical points are nondegenerate with distinct values. They are isolated and finite, and the singularities are nodes. A repeated component would give infinitely many singularities. Distinct complementary effective parts of bidegrees $(i,j)$ and $(k,l)$ have intersection $il+jk\ge3$ when both are nonzero and $i+k,j+l\ge3$. Indeed if an entry vanishes this is immediate, and otherwise $il+jk\ge i+k$. A single transverse node cannot account for these intersections. A smooth bicubic has genus four, so a single node gives genus three on normalization.

\subhead{Counting, including a degeneration}
More generally suppose the base conditions hold and all critical points are Morse except possibly for ordinary cusps of level curves. Write $n_1,n_2$ for the numbers of nodes and cusps over all finite levels. A regular fiber in $U$ has Euler characteristic $2-2g-s$. A node adds one and a cusp adds two, even when several singularities have the same value. Indeed normalization adds one to the structure sheaf Euler characteristic for each of these singularities, and identification of the two branches at a node costs one topological unit. This argument also applies to a disconnected normalization. Integrating the fiber Euler characteristics of $f$ over $\CC$ by additivity and constructible stratification gives
\begin{equation}\label{euler}
 4-\chi(D)=2-2g-s+n_1+2n_2.
\end{equation}
In particular $n_1=N$ for the general pencil.

Both $u,v$ are positive. The support $D$ is connected since a partition into disjoint effective parts would have intersection zero, forcing all components to be fibers of the same ruling. Its second Betti number is the number of components, at most $u+v$. Hence $\chi(D)\le1+u+v$. The excess in \eqref{count} equals
\[
 (a-1)(v-1)+(b-1)(u-1)+1+u+v-\chi(D).
\]
It vanishes exactly for $u=v=1$ and $\chi(D)=3$, as asserted.

\section{The permutations}
We use the ordered-pair and simple-branch argument of Harris \cite{H}. On the good open set the critical points form a covering of degree $N$. Each persists by the implicit function theorem, and \eqref{euler} exhausts the sheets. Evaluation identifies this covering with the covering of answers. For distinct $P,Q\in U$, the equations $\dd f(P)=\dd f(Q)=0$ have constant rank four in $F$. Their incidence is a vector bundle over $U^2$ minus its diagonal. Its restriction to the good open set is nonempty and irreducible, hence path connected. This gives double transitivity.

\subhead{A single ordinary cusp}
Consider the incidence of $(F,P)$ with $\dd f(P)=0$ and $\det\operatorname{Hess}_P f=0$. It is irreducible of dimension $m-1$ by second-jet surjectivity and irreducibility of the determinant on symmetric $2$ by $2$ matrices. At a general pair the Hessian has rank one and the cubic along its kernel is nonzero by third-jet surjectivity. The corresponding level curve has an ordinary cusp by the holomorphic splitting lemma, with local equation $w^2+z^3=0$.

We check that a general such pair has no second degenerate critical point $Q$. When both coordinates differ, independent second jets give dimension at most $m-6+4=m-2$. When one agrees, the pair varies in dimension three. The four first-derivative conditions are independent, and degeneracy at $P$ adds at least one. Indeed, with $P=(0,0)$ and $Q=(\infty,0)$ the section $xy$ has zero first jets at both and after division by $H$ has Hessian determinant $-H(P)^{-2}$ at $P$. The other ruling is identical. The bound is again $m-2$.

The base conditions still hold. For $Q\in D_{\rm sm}$ not aligned with $P$, tangency imposes two conditions independently of the second jet at $P$, against three parameters for $(P,Q)$. For aligned pairs there are at most two parameters. Here $\dd f(P)=0$ and $F(Q)=0$ impose three conditions, and the same mixed term shows that the Hessian condition adds a fourth. For a singular $Q$ there are only finitely many choices of $Q$, and these same four conditions apply whether or not the points are aligned. All bad loci therefore have dimension at most $m-2$.

\subhead{The loop}
At this section there are $N-2$ other critical points by \eqref{euler}. Each continues singly. Vary $F$ along a general line $F+\lambda G$ and use local coordinates $z,w$ with Hessian kernel the $z$-axis. Solve the $w$-derivative equation first. The remaining equation $h(z,\lambda)=0$ has $h=h_z=0$, $h_{zz}\ne0$ and $h_\lambda=(G/H)_z(P)\ne0$ at the origin. The mixed Hessian entry vanishes there, so elimination contributes nothing to these last two derivatives. Solving for $\lambda$ gives a double zero in $z$ and, after a holomorphic coordinate change, $\lambda=z^2$.

The bad set lies in a proper algebraic subset, so a small punctured disk on the general line lies in the good open set. The two local sheets and the $N-2$ continuing sheets account for all $N$ points. In particular no further sheets can arrive from $D$. One turn exchanges just the two local sheets. Double transitivity conjugates this transposition to every transposition, proving Theorem~\ref{main}. The calculation over $V$ is unchanged over a complement of $\CC H$, since adding a multiple of $H$ adds a constant to $f$.

\begin{corollary}
No fixed invertible linear change of coefficient coordinates permits a general completion by radicals, even if only one answer is required.
\end{corollary}
\begin{proof}
Geometric monodromy is the Galois group over the rational function field of the other coordinates. Transitivity makes the equation for the answers irreducible. A radical expression for one root would put all its conjugates in a solvable normal extension. But $S_N$ is nonsolvable since $N\ge13$.
\end{proof}

\section{The bicubic and the scope of the result}
For a missing monomial $x^iy^j$ the support $D$ is a grid of $u$ vertical and $v$ horizontal fibers. Here $u=1$ at $i=0,3$ and $u=2$ otherwise, and similarly for $v$ and $j$. Thus $\chi(D)=2u+2v-uv$. \par\noindent A smooth bicubic direction gives $34$ answers. For monomials we obtain, indexing from zero,
\[
 (N_{ij})=\begin{pmatrix}
 13&15&15&13\\15&18&18&15\\15&18&18&15\\13&15&15&13
 \end{pmatrix}.
\]

\subhead{A Newton polygon check}
The same counts follow from Kouchnirenko's formulas \cite[Theorems II and III]{K}. Inverting or exchanging coordinates reduces the possibilities for $f=F/H$ to three. At a corner, $f$ is a polynomial on $\CC^2$ with Newton number $2\cdot9-3-3+1=13$. This convenient polynomial is generically nondegenerate at infinity, hence tame by Broughton \cite{B}. At an interior lattice point the Laurent polygon contains the origin in its interior, giving $2\cdot9=18$ critical points on $(\CC^*)^2$.

On an open edge we may take $f$ on $\CC\times\CC^*$ with exponents in $[0,3]\times[-1,2]$. Substitute $x=z+z^{-1}$. The Newton polygon of $f(z+z^{-1},y)$ is $[-3,3]\times[-1,2]$, giving $36$ critical points on the torus. Indeed, the vertical edge polynomials have simple nonzero roots generically, and the horizontal ones come from general cubics with simple roots avoiding $\pm2$. This verifies face nondegeneracy despite the symmetry in $z$. At each of $z=\pm1$ the $z$-derivative vanishes automatically and $y^2 f_y(\pm2,y)$ is a cubic with three simple nonzero roots. Generically $f_x$ is nonzero there, since the value and first $x$-derivative along a fixed line can be varied independently. These six critical points are simple. All others occur in pairs over critical points of $f$, giving $(36-6)/2=15$. Theorem~\ref{main} ensures distinct critical values for the original pencil.

\subhead{An exact example}
Take $F+t=x^3y^3+x^3+y^3+x+2y+t$. At infinity the two edge polynomials are $z^3+1$ with simple roots, and the opposite corner is absent. The affine gradient equations are $3x^2(y^3+1)+1=3y^2(x^3+1)+2=0$. Eliminating $x$ gives
\[
 \begin{aligned}
 P(y)&=3(3y^2+2)^2(y^3+1)^3+y^4=0,\\
 x&=(3y^2+2)(y^3+1)/y^2,\qquad
 t=-(9y^5+10y^3+6y^2+4)/(3y^2).
 \end{aligned}
\]
Neither $y$ nor $y^3+1$ vanishes, and substitution proves the converse. Here is a short arithmetic check. Modulo $89$, $P$ is irreducible of degree $13$. The formula for $t$ gives degree at most five for $y$ over $\mathbb Q(t)$, hence $\mathbb Q(y)=\mathbb Q(t)$ by primality. The thirteen conjugate answers are distinct. The elimination uses only units locally, so the simple roots give nonsingular Hessians. The archive also gives a direct proof over $\CC$ by polynomial identities.

In fact the thirteen answers have Galois group $S_{13}$ over $\mathbb Q$. Modulo $41$, $P$ has distinct irreducible factors of degrees $2$ and $11$, the quadratic being $y^2-3y+7$. Frobenius at $41$ has cycle type $(2,11)$, so its eleventh power is a transposition. Frobenius at $89$ is a $13$-cycle. Conjugating the transposition by powers of the cycle gives the edges of a connected graph, since every nonzero step generates $\mathbb Z/13\mathbb Z$. The corresponding transpositions generate $S_{13}$. The field equality above transfers the action from the roots of $P$ to the answers.

\section{Relation to prior work}
Let $\D\subset\PP(V)$ be the discriminant. It is an irreducible hypersurface by the one-point incidence and the existence of a one-node member. Lines through $[H]$ give its projection from that point, with the center itself omitted. For $[H]$ outside $\D$ or smooth on it, full symmetry already follows from Cifani and Moschetti \cite[Definition~1.1 and Theorem~1.3]{CM}. Indeed their exceptional locus lies in a finite union of proper linear subspaces. An exceptional point would have an irreducible orbit under $\mathrm{SL}_2\times\mathrm{SL}_2$ contained in one such subspace, whereas the orbit spans by irreducibility of the tensor product of the two binary-form representations.

The case left open by that argument is $[H]\in\D_{\rm sing}$. This includes every monomial above, since the residual degree is at most $18$ out of $34$. Indeed, the discriminant has degree $34$ by the smooth-direction count. Its intersections at finite answers are simple since $H(P)\ne0$ gives a transverse variation of the critical value. The degree drop therefore equals the multiplicity at the center. The two equations $\dd(F/H)=0$ share their coefficients, so the generic sparse-system theorem \cite{E} does not apply directly. Esterov and Lang \cite[Theorem~1.1]{EL} determine the Galois group of a univariate polynomial depending on parameters when the joint polynomial is generic for its support. Here the polynomial in $t$ is the discriminant evaluated at $F+tH$. Its coefficients are constrained by this substitution, and genericity for its support does not follow from varying $F$. Lins Neto and Pereira \cite[Appendix]{LP} give a related monodromy argument for the singularities of a full family of foliations. Here the family is restricted by the fixed denominator, and the base and cusp checks are essential.

\section{Formal verification}
The Lean theorem \texttt{full\_symmetric\_monodromy} takes only $a,b\ge3$ and $H\ne0$ as hypotheses. It constructs a nonempty Zariski open set, proves the count and equality criterion in Theorem~\ref{main}, excludes factorizations, verifies the unique node and proves full monodromy on the actual values of $t$. We describe how the formal proof constructs the covering and computes its degree.

\subhead{An affine description of the ordered pairs}
Shrink the good open set so that all critical points are in the finite chart and have pairwise distinct first coordinates. The excluded point and pair incidences have dimensions at most $m-2+1$ and $m-4+3$. To parametrize an ordered pair, start with arbitrary $P,Q$ with different first coordinates, values $t,r$ and a trial numerator $K$. Subtract the cubic interpolants of $j^1_P(K+tH)$ and $j^1_Q(K+rH)$, each with zero first jet at the other point. Use $\ell=(x-x_Q)/(x_P-x_Q)$ at $P$ and interchange the indices at $Q$. The corrected numerator is rational in the data with denominators powers of $x_P-x_Q$. The construction is onto, since a valid numerator needs no correction. Its domain over the good set is Zariski open. The complex line between any two inputs there misses only finitely many parameters, which proves path connectedness directly.

\subhead{The Euler calculation}
Put $D_x=\{y:(x,y)\in D\}$. Lean uses the constructible Euler integral
\[
 \chi(D)=2v+\sum_{x\in\PP^1}\bigl(\epsilon(D_x)-v\bigr),
 \qquad \epsilon(S)=
 \begin{cases}2&S=\PP^1,\\ \#S&S\text{ finite}.\end{cases}
\]
Indeed, away from finitely many fibers the projection is a covering of degree $v$, so additivity gives this formula. Lean proves that the sum has finite support and that it is invariant under the coordinate changes used in the proof.

In suitable coordinates write the reduced equation as $W(x)G(x,y)=0$, where $W$ accounts for the vertical components. Put $w=\deg W$ and $r=u-w$. The two polars
\[
 A=WG(F_x-FH_x/H),\qquad B=G(F_y-FH_y/H)
\]
are polynomials even for nonreduced $H$. In both the general pencil and the chosen degeneration Lean computes the total weight of the critical points above each $x$ as
\[
 \operatorname{ord}_x\operatorname{Res}_y(A,B)
 -\operatorname{ord}_x\operatorname{Res}_y(G,B)+\delta_x,
 \qquad
 \delta_x=\begin{cases}0& W(x)=0,\\ v-\#D_x&\text{otherwise}.\end{cases}
\]
Here the orders are those of the homogenized resultants, neither of which vanishes at infinity in these coordinates. We use the prescribed $y$-degrees $b+v$, $b+v-2$ and $v$ for $A,B,G$, respectively. The proof checks the orders by following local branches after a power substitution. A node has weight one and the cusp has weight two. Summing gives
\[
 (a+u-2)(b+v-2)+(b+v)(a+r)-r(b+v-2)-v(a+r)+\sum_x\delta_x.
\]
\noindent Substituting $\chi(D)=2w+(2-w)v-\sum_x\delta_x$ gives \eqref{count}.

\newpage
\subhead{The cusp and the obstruction to a choice}
After moving the origin off $D$, the formal proof sets the coefficients of $1,x,y,x^2,xy$ to zero and keeps those of $y^2$ and $x^3$ nonzero. It proves that the remaining coefficients can be chosen so that every other critical point is nondegenerate and the boundary tests still hold. The square coordinate gives the transposition. The formal proof first constructs a covering by marking each critical point. On the good open set the critical values are distinct, so evaluation identifies this covering with the graph of the answers. Transporting lifted loops back through the coordinate changes gives the action on the original coefficient space.

\subhead{Scope of verification}
The file \texttt{NoChoice.lean} proves that no continuous rule works on any nonempty Zariski open set and deduces the linear case as in \S1. Lean also checks the thirteen affine answers in the example and the radical obstruction for an irreducible polynomial with full symmetric Galois group of degree at least five. The Newton polygon check and the arithmetic $S_{13}$ argument are separate from the Lean proof. The archive includes a Python check of the two modular factorizations. The comparison of the Euler integral with cohomological Euler characteristic and the monodromy--Galois identification are classical steps outside the formalization. \leanarchive

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.\par}

\end{document}